\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[2]
\DeclareMathOperator{\Var}{Var}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\title{Sharp Second-Order Asymptotics and Limiting Profiles of Harmonic Matrix-Exponential Distributions}
\author{Xing Li}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the infimum of the squared coefficient of variation of harmonic matrix-exponential distributions with common damping and equally spaced frequencies. We obtain a sharp second-order asymptotic expansion, including the exact constant in the normalized correction term. The lower bound exploits the group-delay deficit of a finite pole array and the phase contribution of amplitude decay outside the array. The upper bound uses quadrature on the unit circle with an exponential weight and a two-damping reweighting construction. We establish a finite-order concentration inequality for causal rational probability amplitudes and solve the associated variational relaxation exactly. For first-order asymptotically optimal sequences, the frequency-domain amplitude converges to the Dirichlet ground state of an interval, and the rescaled empirical measures of poles and upper-half-plane zeros converge to the same uniform distribution. We also determine the leading terms of the damping and the mean deficit for second-order asymptotically optimal sequences.
\end{abstract}


\section{Model and main results}

Matrix-exponential random times can approximate deterministic deadlines while retaining a representation amenable to matrix computations. The squared coefficient of variation measures concentration independently of the mean scale. Battagliola and Peralta \cite[Theorem 2.6]{BPR} proved that the minimum squared coefficient of variation among matrix-exponential distributions of order at most \(N\) with real spectrum is asymptotic to \(\pi^2/N^2\).

Let \(X\) be a nonnegative random variable with positive mean. Write its squared coefficient of variation as \(v(X)=\Var(X)/(\EE X)^2\). Consider densities of the form
\begin{equation}\label{eq:model}
 f(t)=C\e^{-\beta t}T(t)\1_{\{t\ge0\}},
 \qquad \beta>0,
\end{equation}
where \(T\) is a nonzero nonnegative trigonometric polynomial of degree at most \(L\), and \(C>0\) is determined by normalization. The frequency spacing can be set to \(1\) by rescaling time, under which \(v\) is invariant. Set \(n=L+1\) and \(N=2L+1=2n-1\), and denote by \(v_L^{\mathrm H}\) the infimum of \(v\) over these densities. The possible poles of the Laplace transform are \(-\beta+ij\), \(-L\le j\le L\), so the representation has order at most \(N\).

Battagliola and Peralta \cite[Corollary 3.4]{BPH} proved that \eqref{eq:model} has the same infimum as the classical family of products of squared cosines. Using a construction with sine coefficients, they obtained \(\limsup N^2v_L^{\mathrm H}\le1\) \cite[Corollary 4.4]{BPH}, and posed the question of first-order sharpness in Section 6 of their paper. Sunil \cite[Corollary 1.1]{Sunil} obtained the first-order limit \(N^2v_N^{\mathrm{ME}}\to1\) for general matrix-exponential distributions, as well as an upper bound on the order of the correction, and conjectured in Section 14 that the correction in the general case is \(\Theta(\sqrt{\log N/N})\). Starting from a phase budget for rational amplitudes, we derive a finite-order lower bound for the harmonic family, determine its sharp second-order constant, and characterize near-optimal sequences.

\begin{theorem}\label{thm:main}
Let \(y_N\in(0,1)\) be the unique solution of
\[
 (N+1/2)y_N+\frac{\arcsin y_N}{\pi}=1
\]
Then
\begin{equation}\label{eq:finit}
 v_L^{\mathrm H}\ge\frac{y_N^2}{1-y_N^2}\ge\frac{1}{(N+1)^2}.
\end{equation}
As \(L\to\infty\),
\begin{equation}\label{eq:constants}
 N^2v_L^{\mathrm H}
 =1+\frac{2\sqrt{14}}{\pi}\sqrt{\frac{\log N}{N}}
 +o\!\left(\sqrt{\frac{\log N}{N}}\right).
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:harmonic}
For a sequence of densities of the form \eqref{eq:model} satisfying \(N^2v(X_n)\to1\), let \(\mu_n\) be the mean in the original time scale and set \(Z_n=n(X_n/\mu_n-1)\). The density of \(Z_n\) converges in \(L^1\) to
\begin{equation}\label{eq:rho}
 \rho_*(z)=\frac{\cos^2(\pi z)}{2\pi^2(z^2-1/4)^2},
\end{equation}
with continuous extension \(1/2\) at \(z=\pm1/2\). Moreover,
\[
 \EE Z_n^2\to\frac14,\qquad
 \mu_n\to2\pi,\qquad \beta_n=o(n),\qquad
 \beta_n-\frac{\log n}{\pi}\to+\infty.
\]

Let \(\varepsilon_n=\sqrt{\log n/n}\). If in addition \(N^2v(X_n)\le1+C\varepsilon_n\) for a fixed \(C\), then
\begin{align}
 \frac{5}{4\pi}\log n-\frac{1}{4\pi}\log\log n-O(1)
 &\le\beta_n=O(\log n),\label{eq:beta}\\
 c\varepsilon_n\le 2\pi-\mu_n&\le C'\varepsilon_n
 \label{eq:delta}
\end{align}
for all sufficiently large \(n\), where \(c>0\) and \(C'>0\) may depend on \(C\).
If \(N^2(v(X_n)-v_L^{\mathrm H})=o(\varepsilon_n)\), then
\begin{equation}\label{eq:sharp-parameters}
 \frac{\beta_n}{\log n}\longrightarrow\frac{5}{4\pi},
 \qquad
 \frac{2\pi-\mu_n}{\varepsilon_n}\longrightarrow\sqrt7 .
\end{equation}
\end{theorem}

\section{A finite-order lower bound for causal rational amplitudes}

We use the Fourier transform \(G(\xi)=(2\pi)^{-1/2}\int g(t)\e^{i\xi t}\dd t\). If \(g\) is supported on \([0,\infty)\) and \(\|g\|_2=1\), we call \(g\) a causal probability amplitude of the density \(|g|^2\). For \eqref{eq:model}, the Fej\'er--Riesz factorization gives \(T(t)=|P(\e^{it})|^2\), where \(\deg P\le L\). Hence
\[
 g(t)=\sqrt C\,\e^{-\beta t/2}P(\e^{it})\1_{\{t\ge0\}}
\]
has a strictly proper rational Fourier transform with all poles in the lower half-plane and denominator degree at most \(n\).

\begin{theorem}\label{thm:phase}
Let \(G\) be the Fourier transform of a causal probability amplitude, strictly proper rational with all poles in the lower half-plane. Let \(m\) be its denominator degree after cancellation and \(k_+\) the number of upper-half-plane zeros of its numerator, counted with multiplicity. Set \(M=m+k_+\). Then \(v=v(|g|^2)\) satisfies
\begin{equation}\label{eq:phase}
 \left(M+\tfrac12\right)\sqrt{\frac{v}{1+v}}
 +\frac1\pi\arcsin\sqrt{\frac{v}{1+v}}\ge1.
\end{equation}
In particular, \(v\ge(M+1)^{-2}\), so that \(v\ge1/(4n^2)\) if \(m\le n\).
\end{theorem}

First normalize the time mean to \(1\). Write \(r=|G|\), and define \(q=\operatorname{Im}(G'/G)\) wherever \(G\ne0\). For any \(\theta>0\), Plancherel's identity gives
\begin{equation}\label{eq:energy}
 \|r\|_2=1,\qquad \int q r^2\dd\xi=1,\qquad
 v+(1-\theta)^2=\int \big[r'^2+(q-\theta)^2r^2\big]\dd\xi .
\end{equation}
The real zeros form a finite set; the derivative decomposition holds elsewhere, and \(r\in H^1(\RR)\). Factor the logarithmic derivative of the rational function according to multiplicities. Each lower-half-plane pole and upper-half-plane zero contributes a positive Poisson kernel \(b/((\xi-a)^2+b^2)\) with integral \(\pi\). Lower-half-plane zeros contribute negative kernels, while real zeros contribute zero to the almost-everywhere phase derivative. Thus \(\int q_+\dd\xi\le B=\pi M\).

\begin{lemma}\label{lem:well}
For \(B>0\), let \(x\in(0,1)\) be the unique solution of \((B+\pi/2)x+\arcsin x=\pi\). Then
\begin{equation}\label{eq:well}
 \inf_{\substack{r\ge0,\ \|r\|_2=1,\ r\in H^1(\RR)\\
                 0\le p\le1,\ \int p\le B}}
 \int [r'^2+(1-p)^2r^2]\dd s=x^2 .
\end{equation}
\end{lemma}

\begin{proof}
Choose \(0<c<1\) and set \(h=1-\sqrt{1-c}\), \(d_0=2h\), and \(a=h/\sqrt c\). Then \(c=h(2-h)\). For \(0\le u\le1\), pointwise minimization gives
\[
 W(u)=\min_{0\le p\le1}\big((1-p)^2u^2+d_0 p\big)-cu^2
 =\begin{cases}
 (1-c)u^2,&u^2\le h,\\
 c(1-u^2)(u^2-a^2)/u^2,&u^2>h .
 \end{cases}
\]
The minimum is attained at \(p=(1-h/u^2)_+\), with \(p=0\) when \(u=0\).
The function \(W\) vanishes at both endpoints and is strictly positive on \((0,1)\). Let \(R=\|r\|_\infty>0\). The energy \(E\) in \eqref{eq:well} satisfies
\begin{align}
 E&\ge c-d_0 R^2B+\int [r'^2+R^2W(r/R)]\dd s \notag\\
  &\ge c+R^2\left[4\int_0^1\sqrt{W(u)}\dd u-d_0B\right].\label{eq:calib}
\end{align}
The second inequality uses \(r'^2+R^2W\ge2|r'|R\sqrt W\) and the chain rule for \(\int_0^{r/R}\sqrt W\) on both sides of a maximum point of \(r\). Functions in \(H^1\) on \(\RR\) have continuous representatives tending to zero at both ends, so such a maximum point exists.

Set \(s_0=(\pi/2-\arctan a)/\sqrt c\) and take
\[
 u(s)=\begin{cases}
 \sqrt{a^2+(1-a^2)\cos^2(\sqrt c\,s)},& |s|\le s_0,\\
 \sqrt h\,\e^{-\sqrt{1-c}(|s|-s_0)},& |s|>s_0.
 \end{cases}
\]
This satisfies \(u(0)=1\) and \(u'=-\sqrt{W(u)}\) for \(s>0\). Take \(r=u/\|u\|_2\) and \(p=(1-h/u^2)_+\). By \(d_0p=W-uW'/2\) and integration by parts, the budget \(J(c)=\int p\) satisfies \(d_0J(c)=4\int_0^1\sqrt W\dd u\). Substituting \(t=u^2=a^2+(1-a^2)\sin^2\phi\) gives
\[
 J(c)=\frac1{\sqrt c}\int_h^1\frac{1-h/t}{\sqrt{(1-t)(t-a^2)}}\dd t
 =\frac{\pi-\arcsin\sqrt c}{\sqrt c}-\frac\pi2.
\]
Here the lower limit for \(\phi\) is \(\arctan a\), the two integrals are \(\pi-2\arctan a\) and \(h\pi/(2a)\), and \(2\arctan a=\arcsin\sqrt c\). Since \(J\) decreases strictly from \(+\infty\) to \(0\), choose \(J(c)=B\). The constructed \(r,p\) attain equality in the pointwise minimization and the chain-rule bounds on both sides; the bracket in \eqref{eq:calib} vanishes. The infimum is therefore \(c=x^2\).
\end{proof}

In \eqref{eq:energy} substitute \(s=\theta\xi\), replace \(r\) by \(\theta^{-1/2}r(s/\theta)\), and replace \(q\) by \(q(s/\theta)/\theta\) before clipping it to \([0,1]\). The budget is unchanged, and clipping can only reduce the phase term. Lemma \ref{lem:well} yields \(v+(1-\theta)^2\ge\theta^2c\) with \(c=x^2\). Taking \(\theta=1/(1-c)\) gives \(v\ge c/(1-c)\) and hence \eqref{eq:phase}. The coarser bound follows from \(\arcsin y\le\pi y/2\). For harmonic amplitudes, \(M\le 2n-1=N\), giving \eqref{eq:finit}. Together with \cite[Corollary 4.4]{BPH}, this gives \(N^2v_L^{\mathrm H}\to1\).

The relaxation with the mean constraint also attains this lower bound. Take the optimal pair \((r,p)\) from Lemma \ref{lem:well} and define \(r_t(s)=\sqrt t\,r(ts)\) and \(p_t(s)=tp(ts)\). The budget is unchanged, and \(p\le1-h\), so two-sided variations near \(t=1\) are feasible. The energy is \(t^2K-2tJ_0+1\), where \(K=\int(r'^2+p^2r^2)\) and \(J_0=\int pr^2\). Stationarity \(K=J_0\) and the optimal energy \(c\) give \(J_0=1-c\). Taking \(t=1/(1-c)\) yields \(\int p_t r_t^2=1\) and energy \(c/(1-c)\). The relaxed phase variable is only required to satisfy \(\int q_+\le B\), and we may take \(q=p_t\).

\section{Near-equality stability and distribution of poles and zeros}\label{sec:rigidity}

Let \(G_n\) be the Fourier transform of a causal rational probability amplitude with time mean normalized to \(1\) and denominator degree at most \(n\). Define
\[
 F_n(s)=\sqrt n\,\e^{-ins}G_n(ns),\quad
 r_n=|F_n|,\quad q_n(s)=\operatorname{Im}(G_n'/G_n)(ns),\quad E_n=n^2v_n .
\]
Then
\begin{equation}\label{eq:scaled}
 \|F_n\|_2=1,\quad \int(q_n)_+\dd s\le 2\pi,\quad
 E_n=\|F_n'\|_2^2=\|r_n'\|_2^2+n^2\int(q_n-1)^2r_n^2\dd s .
\end{equation}

\begin{lemma}\label{lem:stability}
Suppose \(E_n=1/4+O(\omega_n)\), where \(\omega_n\to0\) and \(\omega_n\ge n^{-1/2}\). Set \(\eta=n^{-1/2}\). The longest component \(I_n\) of \(\{r_n>\eta\}\) has length \(2\pi+O(\omega_n)\). Let \(\phi_{I_n}\) be the normalized positive Dirichlet ground state on \(I_n\), extended by zero to \(\RR\). There exist \(d_n\ge0\) and \(a_n\in\mathbb C\) such that
\begin{equation}\label{eq:stab}
 \|F_n-a_n\phi_{I_n}\|_{H^1}^2+
 \|r_n-d_n\phi_{I_n}\|_{H^1}^2+
 (E_n-\|r_n'\|_2^2)=O(\omega_n),
 \qquad |a_n|,d_n=1+O(\omega_n).
\end{equation}
\end{lemma}

\begin{proof}
For any \(\tau>0\), write \(A(\tau)=\int\min(1,r_n^2/\tau^2)\dd s\) and \(p_n=\min(1,(q_n)_+)\). By \eqref{eq:scaled} and the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:A}
 A(\tau)\le2\pi+\frac{\sqrt{E_n A(\tau)}}{n\tau}.
\end{equation}
Here \(f_\tau=\min(1,r_n^2/\tau^2)\) satisfies \(f_\tau/r_n\le\sqrt{f_\tau}/\tau\), and \(1-p_n\le|1-q_n|\). Thus \(A(\tau)\le2\pi+O(\eta)\) uniformly for \(\tau\ge\eta\). Set \(U=(1-\eta/r_n)_+F_n\), with value zero at zeros. The radial and tangential derivative decomposition gives
\[
 \|F_n-U\|_2^2=\eta^2 A(\eta),\qquad
 \|F_n'\|_2^2\ge\|U'\|_2^2+\|(F_n-U)'\|_2^2.
\]
Indeed, at \(r_n>\eta\) the radial derivative belongs only to \(U'\), and the sum of squares of the tangential coefficients \(r_n-\eta,\eta\) is at most \(r_n^2\); elsewhere \(U'=0\). Let \(\ell_j\) be the component lengths and \(\ell\) the longest length. The maximum exists because the total length is finite. From
\[
 \sum_j\ell_j\le A(\eta),\quad
 E_n\ge\|U'\|_2^2\ge(\pi/\ell)^2\|U\|_2^2,
 \quad\|U\|_2=1+O(\eta),
\]
we obtain \(\ell=2\pi+O(\omega_n)\), total length \(O(\omega_n)\) for the other components, and \(\|U'\|_2^2-(\pi/\ell)^2\|U\|_2^2=O(\omega_n)\). The spectral gap between the first two Dirichlet eigenvalues on the longest component, together with \(\ell_j=O(\omega_n)\) on the other components, bounds the \(H^1\) energy outside the ground-state projection by \(O(\omega_n)\). The truncation loss has the same order. Applying the same truncation argument to the real amplitude \(r_n\), whose energy is at most \(E_n\), gives approximation by the real ground state and \(\|r_n'\|_2^2\ge1/4-O(\omega_n)\). The phase energy is consequently \(O(\omega_n)\).
\end{proof}

Translating the center of \(I_n\) to zero and allowing for a constant phase gives
\begin{equation}\label{eq:cos}
 \|F_n(\cdot+b_n)-\e^{i\vartheta_n}F_*\|_{H^1}^2=O(\omega_n),
 \qquad F_*(s)=\pi^{-1/2}\cos(s/2)\1_{[-\pi,\pi]}(s).
\end{equation}
When the interval length changes by \(O(\omega_n)\), the ground states and their derivatives differ by \(O(\omega_n)\) on the intersection, and the squared derivative integrates to \(O(\omega_n)\) over the symmetric difference at the endpoints. If only \(E_n\to1/4\) is known, we may take \(\omega_n=|E_n-1/4|+n^{-1/2}\).

Write \(G_n=P_n/Q_n\) and set \(Q_n^\#(z)=\overline{Q_n(\bar z)}\), \(B_n=Q_n^\#/Q_n\), and \(H_n=P_n^\#/Q_n\). On the real axis, \(H_n=B_n\overline{G_n}\), and \(H_n\) is again the Fourier transform of a causal rational amplitude. This conjugation corresponds to the conjugation in finite-dimensional model spaces \cite[Section 5.7 and Chapter 8]{GMR}. For poles \(b_j-ia_j\), define
\begin{equation}\label{eq:D}
 D_n(s)=-i\frac{B_n'(ns)}{B_n(ns)}
       =\sum_j\frac{2a_j}{(ns-b_j)^2+a_j^2}.
\end{equation}
We may use an uncancelled stable denominator for \(Q_n\); the causality of \(H_n\) is preserved. The phase derivative of \(H_n\) at frequency \(ns\) is \(D_n(s)-q_n(s)\).

Let \(\mathcal D\) denote the operator with Fourier multiplier \(|\xi|\). For a smooth compactly supported function \(\phi\),
\[
 \mathcal D\phi(s)=\frac1\pi\,\operatorname{pv}
       \int\frac{\phi(s)-\phi(u)}{(s-u)^2}\dd u .
\]
Consequently, \(\int\mathcal D\phi=0\) and \(\mathcal D\phi(s)=O((1+|s|)^{-2})\). The conjugate rational amplitude satisfies the distributional inequality
\begin{equation}\label{eq:log-phase}
 n(D_n-q_n)\ge\mathcal D\log r_n.
\end{equation}
Indeed, the Poisson kernel \(P_\alpha(s)=\alpha/(\pi(s^2+\alpha^2))\) satisfies \(\mathcal DP_\alpha=-\partial_\alpha P_\alpha\). From \(\partial_\alpha\log|s+i\alpha|=\pi P_\alpha\), integration in \(\alpha\) gives \(\mathcal D\log|s+i\alpha|=-\pi P_\alpha\). The integration constant is determined by subtracting \(\log\alpha\) from the logarithm as \(\alpha\to\infty\) and using \(\mathcal D\phi=O((1+|s|)^{-2})\) in the test integral. Letting \(\alpha\downarrow0\) shows that a real zero corresponds to \(-\pi\delta_0\).
Applying this identity factor by factor to \(H_n(ns)\), lower-half-plane poles and zeros contribute equally to the two sides of \eqref{eq:log-phase}. An upper-half-plane zero contributes an additional twice the positive Poisson kernel on the left, and a real zero contributes an additional positive point mass on the left. This proves the inequality. The logarithm is locally integrable at real zeros and grows only logarithmically at infinity, so the pairing is absolutely convergent.

\begin{proposition}\label{prop:roots}
Suppose \(E_n\to1/4\). Assign weight \(1/n\) to each root, divide the poles and upper-half-plane zeros of \(G_n\) by \(n\), and translate them by \(-b_n\). Both resulting empirical measures converge weakly to the uniform probability measure on \([-\pi,\pi]\).
\end{proposition}

\begin{proof}
In the translated coordinates, take a nonnegative \(\phi\in C_c^\infty(-\pi,\pi)\). By \eqref{eq:cos}, \(r_n\) is uniformly bounded away from zero on its support and uniformly bounded on the whole line. Since \(\mathcal D\phi\le0\) outside the support, \(\log r_n\) is uniformly bounded above there, and \(\log r_n\) is uniformly bounded on the support, we have \(\int\log r_n\,\mathcal D\phi\ge-C_\phi\). By \eqref{eq:log-phase},
\begin{equation}\label{eq:local-rigidity}
 \int(D_n-q_n)\phi\dd s\ge-O_\phi(n^{-1}).
\end{equation}

Let \(\mathsf P_n,\mathsf Z_n\) be the positive Poisson-kernel measures contributed to the phase derivative by the poles and upper-half-plane zeros, respectively. Each has total mass at most \(\pi\) and mass \(\pi/n\) per root. We have \(D_n\dd s=2\dd\mathsf P_n\) and \(q_n\dd s\le\dd\mathsf P_n+\dd\mathsf Z_n\). On any compact subset of \((-\pi,\pi)\), \(r_n\) converges uniformly to the strictly positive \(F_*\), so \(q_n\to1\) in local \(L^2\). For any vague subsequential limits, \eqref{eq:local-rigidity} gives \(2\dd\mathsf P\ge\dd s\) on this interval, and the positive phase budget gives \(\dd\mathsf P+\dd\mathsf Z\ge\dd s\). The bounds on total mass yield
\[
 \dd\mathsf P=\dd\mathsf Z=\tfrac12\1_{[-\pi,\pi]}\dd s .
\]
Both measures converge, and their total masses tend to \(\pi\).

For \(R>\pi\), a normalized Poisson kernel of width at least \(a>0\) has mass at least \(1-2\arctan(R/a)/\pi\) outside \([-R,R]\); when its center is outside the interval, the exterior mass is at least \(1/2\). Thus kernels of width above any fixed positive threshold account for a vanishing fraction, and the empirical measures of the centers are tight. The approximation property of Poisson kernels for bounded uniformly continuous functions gives the asserted limits of the root measures.
\end{proof}

In \eqref{eq:model}, set \(Q=\e^{-2\pi\beta}\). Periodicity gives the independent decomposition \(X=Y+2\pi K\), with \(Y\in[0,2\pi)\) and \(\Pr(K=k)=(1-Q)Q^k\), and
\begin{equation}\label{eq:geom}
 \mu=\EE Y+\frac{2\pi Q}{1-Q},\qquad
 \Var X=\Var Y+\frac{4\pi^2Q}{(1-Q)^2}.
\end{equation}
Hence \(\mu\le2\pi/(1-Q)\) and \(v\ge Q\). If \(E_n\) is bounded, then
\begin{equation}\label{eq:prebeta}
 Q=O(n^{-2}),\qquad
 \beta\ge\frac{\log n}{\pi}-O(1),\qquad
 \mu\le2\pi+O(n^{-2}).
\end{equation}

Multiplying a harmonic amplitude by a time modulation of unit modulus, we may arrange the real parts of all possible poles symmetrically in the \(s\) coordinate. Using all \(n\) poles in \eqref{eq:D} gives
\begin{equation}\label{eq:lattice}
 D_n(s)=\frac1n\sum_{j=0}^{n-1}
 \frac{2\alpha}{[s-d(j-(n-1)/2)]^2+\alpha^2},\qquad
 d=\frac{\mu}{n},\quad \alpha=\frac{\beta\mu}{2n}.
\end{equation}
The proof of Proposition \ref{prop:roots} also applies to the pole measure of this common denominator. The common width satisfies \(\alpha\to0\), and the translated pole centers become uniformly distributed on \([-\pi,\pi]\). By \eqref{eq:prebeta}, the untranslated centers are bounded, hence \(b_n\) is bounded. Passing to subsequential limits of \(\mu\) and \(b_n\), the empirical measures of equally spaced centers give \(\mu\to2\pi\) and \(b_n\to0\) directly. Then \(\alpha\to0\) gives \(\beta=o(n)\).

By \eqref{eq:cos} and Plancherel's identity, after removing modulation and constant phase, the probability amplitude of \(Z_n\) converges in the weighted space \(L^2((1+z^2)\dd z)\) to
\[
 \psi_*(z)=\frac{\cos(\pi z)}{\sqrt2\,\pi(1/4-z^2)} .
\]
Its squared modulus is \eqref{eq:rho}, giving convergence of the densities and second moments. This density also appears in \cite[Section 14]{Sunil}. By \(Y/\mu\to1\) in probability and the independence of \(Y,K\), the event \(\{Y\ge\pi,\ K\ge1\}\) has probability \((1-o(1))Q\), and on this event \(Z_n\ge c_0 n\). Uniform integrability of the second moments gives \(n^2Q\to0\). Moreover, when \(K=0\), \(Z_n\le n(2\pi/\mu-1)\); since the limiting density has positive mass on every right half-line, necessarily \(n(2\pi-\mu)\to+\infty\).

\section{Second-order lower bound}\label{sec:lower}

We use the symmetric frequency coordinates of \eqref{eq:lattice}. First extend the pole array to an infinite lattice on both sides, and denote its group delay by \(D_n^\infty\). Using the Fourier coefficients \( (\pi/d)\e^{-2\pi\alpha |j|/d}\) of the periodic Poisson kernel gives
\[
 \sum_{j\in\mathbb Z}\frac{\alpha}{(s-jd)^2+\alpha^2}
 =\frac{\pi}{d}\frac{\sinh(2\pi\alpha/d)}
 {\cosh(2\pi\alpha/d)-\cos(2\pi s/d)} .
\]
By \(2\pi\alpha/d=\pi\beta\) and \eqref{eq:prebeta}, as \(\mu\to2\pi\),
\begin{equation}\label{eq:infinite}
 D_n(s)\le D_n^\infty(s),\qquad
 D_n^\infty(s)=\frac{2\pi}{\mu}+O(n^{-1})
\end{equation}
uniformly. Translating the lattice changes only the phase of the cosine term.

\begin{lemma}\label{lem:local}
Suppose \(h\to0\), \(nh^2\to\infty\), \(E_n=1/4+O(h)\), and along the subsequence under consideration \(r_0=r_n(s_n)\ge\kappa h\) for fixed \(\kappa>0\). Choose a nonnegative smooth function \(\phi\) with integral \(1\), supported in a sufficiently small fixed neighborhood of zero, and set \(\phi_n(s)=h^{-1}\phi((s-s_n)/h)\). If \(J\) is separated from the test support, write
\[
 K(u)=\int\frac{\phi_n(s)}{(s-u)^2}\dd s,\qquad m=\int_J K(u)\dd u .
\]
When \(0<m<\infty\),
\begin{equation}\label{eq:log-test}
 \int(D_n-1)\phi_n\dd s\ge -\frac{C}{nh}
 +\frac{m}{2\pi n}\log\frac{m r_0^2}{\int_J K r_n^2\dd u} .
\end{equation}
One may also take \(J=\varnothing\), omitting the logarithmic term. The constant is independent of \(J\). Consequently, if \(D_n\le1-\gamma h\) for \(|s-s_n|\le\lambda h\) with fixed \(\gamma,\lambda>0\), then \(r_n(s_n)=o(h)\).
\end{lemma}
\begin{proof}
By \eqref{eq:stab} and the Lipschitz bound for the ground state,
\[
 |r_n(s)-r_n(t)|\le C(|s-t|+\sqrt{h|s-t|}).
\]
Thus \(r_n/r_0\in[1/2,2]\) on the test support, and on the whole line
\(\log(r_n/r_0)\le C_\kappa+\log(1+|s-s_n|/h)\) (with minus infinity allowed at zeros). By \eqref{eq:scaled}--\eqref{eq:stab},
\[
 \left|\int(q_n-1)\phi_n\dd s\right|
 \le n^{-1}O(\sqrt h)\|\phi_n/r_n\|_2=O((nh)^{-1}).
\]
Using the nonpositivity of \(\mathcal D\phi_n\) outside the support, its scaling, and its quadratic tail decay, the logarithmic pairing outside \(J\) is bounded below by \(-C/h\), independently of \(J\). On \(J\), \(\mathcal D\phi_n=-K/\pi\), and Jensen's inequality gives
\[
 \int_J\log(r_n/r_0)\mathcal D\phi_n\dd u
 \ge\frac{m}{2\pi}\log\frac{m r_0^2}{\int_J K r_n^2\dd u}.
\]
Substitution into \eqref{eq:log-phase} yields \eqref{eq:log-test}. Finally, take \(J=\varnothing\) and choose the test support inside the deficit neighborhood. If \(r_0\ge\kappa h\) along a subsequence, then \(-\gamma h\ge-C/(nh)=-o(h)\), a contradiction.
\end{proof}

Suppose \(N^2v\le1+C\varepsilon_n\). To estimate the parameters of near-optimal sequences, set
\[
 \varDelta=2\pi-\mu,\qquad h=\max\{\sqrt{\beta/n},\varDelta_+\}.
\]
By Section \ref{sec:rigidity}, \(h\to0\), and by \eqref{eq:prebeta}, \(h\gtrsim\varepsilon_n\). If \(h/\varepsilon_n\) is unbounded, pass to a subsequence such that \(E_n-1/4=o(h)\). On this subsequence the squared error in \eqref{eq:stab} is \(o(h)\), and the longest component has length \(2\pi+o(h)\). Denote its endpoint farther from the origin by \(e\). If \(e\) is the left endpoint, conjugating the time-domain amplitude reflects its frequency-domain modulus without changing the density or \(D_n\). We may therefore choose the right endpoint \(e\ge\pi+o(h)\). By the proof of Lemma \ref{lem:stability}, the integral of the squared derivative of the difference between the real truncation \((r_n-\eta)_+\) and its ground-state projection is \(o(h)\), and the difference vanishes at the endpoint. At an interior point at distance \(t\asymp h\) from \(e\), the Cauchy--Schwarz inequality therefore gives a pointwise error \(o(\sqrt{ht})\). The ground state has nonzero slope at the endpoint, and \(\eta=o(h)\), so \(r_n\asymp h\).

If \(\varDelta\le\sqrt{\beta/n}\), then \(\alpha\asymp h^2\). For \(s\in[\mu/2-3\kappa h,\mu/2]\), an integral comparison for the missing lattice points on the right gives
\[
 D_n^\infty(s)-D_n(s)\ge
 \frac{2\alpha}{nd}\int_{3\kappa h+d/2}^\infty\frac{\dd u}{u^2+\alpha^2}
 \ge c_1 h/\kappa
\]
for all sufficiently large \(n\), where \(c_1\) is independent of the fixed \(0<\kappa<1\). This follows from \(d/h\to0\), \(\alpha/h\to0\), and \(nd=\mu\to2\pi\). By \eqref{eq:infinite} we have \(D_n^\infty\le1+C_0h\). Choosing a small fixed \(\kappa\) gives the deficit \(1-D_n\ge\gamma h\). For \(s\ge\mu/2\), \(D_n\) is monotonically decreasing, so the estimate extends over the entire right-hand region. Take \(s_n=e-\kappa h\); its neighborhood of radius \(\kappa h/4\) lies in the deficit region.

If \(\varDelta>\sqrt{\beta/n}\), then \(h=\varDelta\) and \(e\ge\mu/2+h/2+o(h)\). Take \(s_n=e-h/8\). In its neighborhood of radius \(h/32\), \(s-\mu/2\ge h/4\). The same monotone integral comparison and \(\alpha=O(h^2)\) give
\[
 D_n(s)\le\frac{2\alpha}{n}\left((h/4)^{-2}+
 \frac1d\int_{h/4}^\infty u^{-2}\dd u\right)=O(h).
\]
In both cases Lemma \ref{lem:local} gives \(r_n(s_n)=o(h)\), contradicting the interior point estimate. Therefore \(h=O(\varepsilon_n)\). The constants can be chosen uniformly for sequences with \(N^2v\le1+C\varepsilon_n\), since otherwise a contradictory subsequence as above could be chosen at indices exceeding arbitrary multiples of the proposed bound.

By \eqref{eq:cos}, after removing phase and modulation, the squared error of the time-domain amplitude in weighted \(L^2\) is \(O(\varepsilon_n)\). The limiting density satisfies \(\int_{|z|\ge R}z^2\rho_*(z)\dd z=O(1/R)\). Comparing second moments on \(\{Y\ge\pi,K\ge1\}\subset\{Z_n\ge c_0 n\}\) gives \(n^2Q=O(\varepsilon_n)\). Taking logarithms yields the damping lower bound in \eqref{eq:beta}.

Now pass to a subsequence of any second-order near-optimal sequence such that \(a_n=\varDelta/\varepsilon_n\to a\ge0\) and \(\beta/\log n\to b\ge5/(4\pi)\). Both ratios are bounded by the preceding parameter estimates. For any fixed \(x>a/2\), at \(s=\pi-\varepsilon_n x\) we have
\begin{equation}\label{eq:expanded}
 D_n(s)=1+\varepsilon_n\left(\frac{a}{2\pi}-\frac{b}{x-a/2}\right)
 +o(\varepsilon_n),
\end{equation}
uniformly for \(x\) in compact subsets of \((a/2,\infty)\). Indeed, the distance from \(s\) to the first missing lattice point is \(A=\varepsilon_n(x-a_n/2)+d/2\). The missing contribution on the right is
\[
 \frac{2\alpha}{nd}\int_A^\infty\frac{\dd u}{u^2+\alpha^2}
 +O\!\left(\frac{\alpha}{nA^2}\right).
\]
Since \(A\asymp\varepsilon_n\), \(\alpha=O(\varepsilon_n^2)\), and \(2\alpha/(nd)=\beta/n\), its leading term is \(b\varepsilon_n/(x-a/2)\). The missing contribution on the left is \(O(\beta/n)\); thus \eqref{eq:infinite} gives \eqref{eq:expanded}.

\subsection{Amplitude decay outside the array and its phase contribution}

Let \(A_n(s)=\sqrt n H_n(ns)\). Its Fourier transform with negative sign, \(\hat A_n\), is supported on \([0,\infty)\), and \(\|A_n\|_2=1\). Set \(h=\varepsilon_n\). For fixed \(0<\zeta<R\), choose a smooth real cutoff \(0\le\psi\le1\) equal to \(1\) on \([\zeta,R]\) and supported in \((\zeta/2,2R)\), and set \(\chi(s)=\psi((s-\mu/2)/h)\) and \(M=\|\chi A_n\|_2^2\). In the convolution, when \(\xi<-n/2\) and \(\lambda\ge0\), we have \(\xi-\lambda<-n/2\) and \(|\xi|\le|\xi-\lambda|\). By Young's inequality and the rapid decay of \(\hat\psi\), for any fixed \(K>0\),
\[
 \big\|\1_{\xi<-n/2}|\xi|^{1/2}\widehat{\chi A_n}\big\|_2
 \le C\big\|\1_{\xi<-n/2}|\xi|^{1/2}\hat\chi\big\|_1
 \le C_K h^{-1/2}(nh)^{-K}.
\]
Since \(\chi\) is real, Plancherel's identity and the phase derivative of \(A_n\), with \(K=4\), give
\[
 n\int\chi^2(D_n-q_n)r_n^2\dd s
 =\int\xi|\widehat{\chi A_n}|^2\dd\xi
 \ge-\frac n2 M-o(h/n).
\]
On the support of the cutoff, an integral comparison in \eqref{eq:lattice} gives \(D_n=O_\zeta(h)\). The phase energy bound in \eqref{eq:stab} and Cauchy--Schwarz then yield
\[
 (1/2-O_\zeta(h))M\le O(\sqrt{hM}/n)+o(h/n^2).
\]
Absorbing the term \(O(\sqrt{hM}/n)\) on the right by Young's inequality gives
\begin{equation}\label{eq:outside-mass}
 \int_{J_n}r_n^2\dd s=O_{\zeta,R}(h/n^2),\qquad
 J_n=[\mu/2+\zeta h,\ \mu/2+Rh].
\end{equation}

\begin{lemma}\label{lem:strong-edge}
On the subsequence in \eqref{eq:expanded}, let \(x>a/2\). If
\begin{equation}\label{eq:strong-cut}
 \frac{a}{2\pi}<\frac{b+1/(2\pi)}{x-a/2},
\end{equation}
then \(r_n\big(\pm(\pi-hx)\big)=o(h)\).
\end{lemma}

\begin{proof}
By reflection it suffices to prove the assertion on the right. If \(r_0=r_n(\pi-hx)\ge ch\) along a subsequence, apply Lemma \ref{lem:local} with \(s_n=\pi-hx\) and \(J=J_n\). Choose the test support within \(|s-s_n|<h(x-a/2)/4\) and satisfying the local modulus condition in that lemma. For any fixed \(0<\zeta<R\), \(m\asymp h^{-1}\) and \(\sup_J K=O(h^{-2})\). By \eqref{eq:outside-mass},
\[
 \frac{\int_J K r_n^2\dd u}{m r_0^2}
 \le\frac{C}{n^2r_0^2},\qquad
 \log\frac{m r_0^2}{\int_J K r_n^2\dd u}\ge\log n+\log\log n-O(1).
\]
Divide \eqref{eq:log-test} by \(h\), use \(nh^2=\log n\) and \eqref{eq:expanded}, and let \(n\to\infty\) to obtain
\begin{align*}
 \int\phi(v)\left(\frac a{2\pi}-\frac b{x-a/2-v}\right)\dd v
 \ge\frac1{2\pi}\int\phi(v)
 \left(\frac1{x-a/2-v+\zeta}-\frac1{x-a/2-v+R}\right)\dd v .
\end{align*}
First let \(\zeta\downarrow0\) and \(R\to\infty\), and then shrink the test support to zero. This contradicts \eqref{eq:strong-cut}.
\end{proof}

\subsection{Dirichlet energy lower bound}

For \(x>a/2\) satisfying \eqref{eq:strong-cut}, let \(\tau\) be the maximum of the two pointwise amplitudes and \(n^{-1/2}\), and set \(u=(r_n-\tau)_+\). By Lemma \ref{lem:strong-edge} and \eqref{eq:A}, \(\|u\|_2^2=1-o(\varepsilon_n)\), and its nonzero set has length at most \(2\pi+O(n^{-1/2})\). The two points prevent any connected component from crossing them. By local uniform convergence from Section \ref{sec:rigidity}, any fixed interior interval \([-\pi+\delta_0,\pi-\delta_0]\) with \(0<\delta_0<\pi/2\) eventually belongs to the central component. The central component has length at most \(2\pi-2\varepsilon_n x\), and the total length of the others is at most \(2\delta_0+O(n^{-1/2})\), so the central component is the longest. Applying the Poincar\'e inequality to each component gives
\[
 E_n\ge \|u'\|_2^2
 \ge\frac{\pi^2}{(2\pi-2\varepsilon_n x)^2}\big(1-o(\varepsilon_n)\big)
 =\frac14+\frac{x}{2\pi}\varepsilon_n+o(\varepsilon_n).
\]
If \(a=0\), then \(x\) can be any positive constant, contradicting the second-order near-optimal upper bound. Thus \(a>0\). Letting \(x\) approach \(a/2+(2\pi b+1)/a\) from below gives
\begin{equation}\label{eq:subseq}
 \liminf\frac{N^2v-1}{\varepsilon_n}\ge\frac{2}{\pi}
 \left(\frac a2+\frac{2\pi b+1}{a}\right) .
\end{equation}
Excluding subsequences with \(\varDelta/\varepsilon_n\to0\) proves \eqref{eq:delta}. By \(b\ge5/(4\pi)\), \(a/2+(2\pi b+1)/a\ge\sqrt7\), so the right-hand side of \eqref{eq:subseq} is at least \(2\sqrt7/\pi\). If a sequence attains this lower bound, the equality condition in the arithmetic--geometric mean inequality and the lower bound on \(b\) give \(a=\sqrt7\) and \(b=5/(4\pi)\) on every convergent subsequence.

\section{Second-order upper bound}\label{sec:upper}

\subsection{Minimum weighted squared chordal distance on the circle}

Let \(\dd\nu_\beta(t)=\e^{-\beta t}\dd t\) on \(0\le t<2\pi\), let \(\varPhi_j\) be the monic orthogonal polynomial on the unit circle for this weight, and write its reversed polynomial as \(y_j(z)=\varPhi_j^*(z)=z^j\overline{\varPhi_j(1/\bar z)}\). This exponential weight corresponds to the purely imaginary parameter \(i\beta\) in \cite[Theorems 3.1 and 4.1]{Ranga}. Write \(\varPhi_j(z)=\sum_{k=0}^j f_k z^k\). Orthogonality is equivalent to \(\sum_{k=0}^j f_k/(x-k)=0\) at \(x=l-i\beta\), \(0\le l<j\). The monic condition gives
\begin{equation}\label{eq:cauchy-opuc}
 \sum_{k=0}^j\frac{f_k}{x-k}
 =C_j\frac{\prod_{l=0}^{j-1}(x-l+i\beta)}{\prod_{k=0}^j(x-k)},\qquad
 C_j=\frac{j!}{\prod_{k=1}^j(k+i\beta)} .
\end{equation}
Comparing the first two terms at infinity yields \(\varPhi_j(1)=C_j\) and \(\varPhi_j'(1)/\varPhi_j(1)=j+ij\beta\). Furthermore, by \(\|\varPhi_j\|_{\nu_\beta}^2=\langle z^j,\varPhi_j\rangle_{\nu_\beta}\), substituting \(x=j-i\beta\) into \eqref{eq:cauchy-opuc} gives
\begin{equation}\label{eq:opuc-norm}
 \|\varPhi_j\|_{\nu_\beta}^2=\frac{1-\e^{-2\pi\beta}}{\beta}|C_j|^2 .
\end{equation}
Here the inner product is linear in the second argument.

Write \(c_k\) for the coefficients of \(y_j\). The residue formula in \eqref{eq:cauchy-opuc} gives
\[
 c_0=1,\qquad
 \frac{c_{k+1}}{c_k}=\frac{(j-k)(k+i\beta)}{(k+1)(j-k-i\beta)}
 \quad(0\le k<j),\qquad
 |c_j|=\frac{\beta}{\sqrt{j^2+\beta^2}} .
\]
We obtain the first-order differential identity
\begin{equation}\label{eq:opuc-ode}
 (1-z)y_j'(z)=i\beta y_j(z)-\kappa_j\varPhi_j(z),\qquad
 \kappa_j=(j+i\beta)c_j,\qquad|\kappa_j|=\beta .
\end{equation}
See also \cite[Equation (41) and the subsequent differential relations]{BFR}. Indeed, the coefficient of index \(k\) in \((1-z)y_j'-i\beta y_j\) is \(i\beta c_k(k+i\beta)/(j-k-i\beta)\). The ratio of adjacent coefficients agrees with that of \(\bar c_{j-k}\), and the leading coefficient is \(-\kappa_j\). Hence \eqref{eq:opuc-ode} holds.

Take \(j=m+1\). Define the finite Blaschke product \(B(z)=z\varPhi_j(z)/y_j(z)\) of degree \(j+1\). On the unit circle write \(B(\e^{it})=\e^{i\varPsi(t)}\), \(p(t)=\varPsi'(t)>0\). For a given \(\vartheta\) there is a unique \(d_*\in(0,\pi)\) such that
\begin{equation}\label{eq:gap}
 \varPsi(\vartheta+d_*)-\varPsi(\vartheta-d_*)=2\pi.
\end{equation}
Let \(z_\pm=\e^{i(\vartheta\pm d_*)}\), \(\lambda=B(z_\pm)\), \(\varphi_j=\varPhi_j/\|\varPhi_j\|_{\nu_\beta}\), and set
\[
 P_m(z)=\frac{z\varphi_j(z)-\lambda\varphi_j^*(z)}{(z-z_-)(z-z_+)} .
\]
This is a polynomial of degree \(m\). The circular quadrature rule with all \(j+1\) roots of \(B(z)=\lambda\) as nodes is exact for trigonometric polynomials of degree at most \(j\), with weights \((|\varphi_j^*(z)|^2p(t))^{-1}\), where \(z=\e^{it}\). This follows from the Christoffel--Darboux identity on the unit circle \cite[Section 2 and Remark 2 following Theorem 4.1]{MSS}. The reproducing kernels at distinct nodes are orthogonal by the Christoffel--Darboux formula, with diagonal values \(|\varphi_j^*(z)|^2p(t)\), giving the quadrature weights.

At each node the squared chordal distance \(4\sin^2((t-\vartheta)/2)\) is at least \(4\sin^2(d_*/2)\). For any polynomial of degree at most \(m\), quadrature is exact both for its squared modulus and for its squared modulus multiplied by the squared chordal distance. The corresponding expected squared chordal distance is therefore at least this value. The polynomial \(P_m\) vanishes at all nodes other than \(z_\pm\) and attains the bound. Let the normalized density be
\[
 h_m(t)=\e^{-\beta t}|P_m(\e^{it})|^2/\|P_m\|_{\nu_\beta}^2 .
\]
The quadrature formula gives its expected squared chordal distance and the norm of \(P_m\):
\nopagebreak
\begin{align}
 \int_0^{2\pi} 4\sin^2((t-\vartheta)/2)h_m(t)\dd t
 &=4\sin^2(d_*/2)=:\ell_{m,\beta}, \label{eq:weighted-chord}\\
 \|P_m\|_{\nu_\beta}^2
 &=\frac{p(\vartheta-d_*)+p(\vartheta+d_*)}{|z_+-z_-|^2}.\label{eq:weighted-mass}
\end{align}
The second identity uses the fact that the derivative of the numerator at \(z_\pm\) is \(B'(z_\pm)\varphi_j^*(z_\pm)\), and \(|B'(z_\pm)|=p(\vartheta\pm d_*)\).

\subsection{Node spacing and the wrap-around tail}

Take \(m=L\), \(\varepsilon=\sqrt{\log L/L}\), \(\delta=A\varepsilon\), and \(\vartheta=2\pi-\delta\), with \(A>0\) fixed. In this subsection the damping of the quadrature weight is \(\hat\beta=7\log L/(4\pi)\); that is, in the preceding circle formulas set \(\beta=\hat\beta\). The damping of the actual density is \(\beta=5\log L/(4\pi)\). Let
\[
 U(t)=\frac{\kappa_j}{1-\e^{it}},\qquad
 V(t)=\e^{-\hat\beta t}|\varphi_j^*(\e^{it})|^2 .
\]
By \eqref{eq:opuc-ode} and \(B(\e^{it})=\e^{i(j+1)t}\overline{y_j(\e^{it})}/y_j(\e^{it})\),
\begin{align}
 p(t)&=j+1+\hat\beta\cot(t/2)+2\operatorname{Re}(U(t)\e^{i\varPsi(t)}),\label{eq:opuc-delay}\\
 (\log V(t))'&=2\operatorname{Im}(U(t)\e^{i\varPsi(t)}).\label{eq:opuc-mod}
\end{align}
On \(|t-\vartheta|\le C/L\), \(p(t)=L+2+O(\hat\beta/\delta)\) uniformly, so \(d_*\sim\pi/L\). Integrate \eqref{eq:opuc-delay} over \([\vartheta-d_*,\vartheta+d_*]\). Freezing \(U(t)\) and the cotangent term at \(\vartheta\) incurs integration errors of \(O(\hat\beta d_*^2/\delta^2)=O(L^{-1})\). For the oscillatory term, change variables by \(v=\varPsi(t)\) using \eqref{eq:gap}. The integral of the constant-coefficient term over one full period vanishes, and
\[
 \left|\int_{\vartheta-d_*}^{\vartheta+d_*}\e^{i\varPsi(t)}\dd t\right|
 \le 2\pi \sup\left|p(t)^{-1}-(L+2)^{-1}\right|
 =O\!\left(\frac{\hat\beta}{L^2\delta}\right).
\]
After multiplication by \(U(\vartheta)\), the bound is still \(O(\varepsilon^2)=o(\varepsilon)\). Since \(\hat\beta\cot(\vartheta/2)=-2\hat\beta/\delta+O(\hat\beta\delta)\), we obtain
\begin{equation}\label{eq:weighted-gap}
 \ell_{L,\hat\beta}
 =\frac{\pi^2}{(L+2-2\hat\beta/\delta)^2}\big(1+o(\varepsilon)\big).
\end{equation}

By \eqref{eq:opuc-delay}--\eqref{eq:opuc-mod},
\[
 (Vp)'=V\left(-\frac{\hat\beta}{2\sin^2(t/2)}
                    +2\operatorname{Re}(U'(t)\e^{i\varPsi(t)})\right)\le0,
\]
since \(|U'|=\hat\beta/(4\sin^2(t/2))\). Equation \eqref{eq:opuc-norm} gives \(V(0+)=\hat\beta/(1-\e^{-2\pi\hat\beta})\), and \(y_j'(1)/y_j(1)=ij\hat\beta\) gives \(p(0)=j+1\). Thus \(V(t)p(t)\le (j+1)\hat\beta/(1-\e^{-2\pi\hat\beta})\). For \(0<t\le\pi\), \eqref{eq:opuc-delay} gives \(p(t)\ge j+1-\hat\beta\tan(t/4)\). For \(\pi\le t\le2\pi-\delta/2\) we have \(p(t)\ge j+1-O(\hat\beta/\delta)\). Consequently, \(V(t)=O(\hat\beta)\) on \(0\le t\le2\pi-\delta/2\).

Let \(u\) be the representative of \(t-\vartheta\) in \([-\pi,\pi)\). If \(|u|\ge2d_*\), then \(|(\e^{it}-z_+)(\e^{it}-z_-)|\ge c|u|^2\). From \eqref{eq:weighted-mass}, \(d_*\asymp L^{-1}\), and \(p\asymp L\) at the two nodes, we have \(\|P_L\|_{\nu_{\hat\beta}}^2\gtrsim L^3\). Hence
\begin{equation}\label{eq:weighted-tail}
 h_L(t)\le \frac{CV(t)}{L^3 |u|^4}\qquad(|u|\ge 2d_*).
\end{equation}

\subsection{Second moment after reweighting}

Take \(T(t)=|P_L(\e^{it})|^2\), of degree at most \(L\). Write \(\gamma=\hat\beta-\beta=(\log L)/(2\pi)\). The actual first-period density is proportional to \(h_L(t)\e^{\gamma(t-\vartheta)}\). Its normalizing denominator \(D_0\) can be estimated on \(|u|\le\delta/2\) using \(\e^{\gamma u}\ge1-\gamma |u|\). By \eqref{eq:weighted-chord} and Cauchy--Schwarz,
\begin{equation}\label{eq:reweight-norm}
 D_0\ge1-O\!\left(\ell_{L,\hat\beta}/\delta^2+
                   \gamma\sqrt{\ell_{L,\hat\beta}}\right)
 =1-o(\varepsilon).
\end{equation}

First consider the wrap-around interval \(0\le t<\pi-\delta\), where \(u=t+\delta\) and \((t-\vartheta)^2\le4\pi^2\). For \(0\le t\le1/\log L\), \(\e^{\gamma(t-\vartheta)}=O(L^{-1})\). By \eqref{eq:weighted-tail} and \(V=O(\hat\beta)\), the contribution of this interval to the numerator of the second moment is
\[
 O\!\left(\frac{L^{-1}\hat\beta}{L^3\delta^3}\right)
 =O\!\left(L^{-5/2}(\log L)^{-1/2}\right).
\]
For \(1/\log L\le t<\pi-\delta\), \(\e^{\gamma(t-\vartheta)}=O(L^{-1/2})\), and the corresponding contribution is at most \(O(L^{-7/2}\hat\beta(\log L)^3)\). Both terms are \(o(\varepsilon/L^2)\).

On the remaining interval, \(t-\vartheta=u\in[-\pi,\delta)\). By \(u^2\le4\sin^2(u/2)+Cu^4\) and \eqref{eq:weighted-tail},
\(\int_{-\pi\le u<\delta}u^2h_L(t)\dd t\le\ell_{L,\hat\beta}+O(L^{-3})\). Here the fourth moment on \(|u|<2d_*\) is at most \((2d_*)^4\), and the rest is bounded using \(\int V=1\). Reweighting only decreases this numerator for \(u\le0\); for \(0<u<\delta\), since \(\gamma\delta=o(1)\), \(\e^{\gamma u}-1\le C\gamma u\).

To bound the positive-side third moment it suffices to estimate the mass of \(V\) near the right endpoint. By the monic recurrence \(\varPhi_{k+1}=z\varPhi_k+\overline{c_{k+1}}\varPhi_k^*\) and \eqref{eq:opuc-norm}, for \(k\ge j\) we have
\[
 \|z\varphi_k-\varphi_{k+1}\|_{\nu_{\hat\beta}}
 \le\frac{C\hat\beta}{L}.
\]
Iteration yields \(\|z^l\varphi_j-\varphi_{j+l}\|_{\nu_{\hat\beta}}\le Cl\hat\beta/L\). By orthogonality and \(|\varphi_j|=|\varphi_j^*|\) on the circle, \(\left|\int\e^{ilt}V(t)\dd t\right|\le Cl\hat\beta/L\) for \(l\ge1\). Set \(M=\lfloor1/\delta\rfloor\). The peak-normalized Fej\'er kernel \(K_M(t)=|M^{-1}\sum_{k=0}^{M-1}\e^{ikt}|^2\) has a fixed positive lower bound on \(2\pi-\delta/2\le t<2\pi\). Hence
\begin{equation}\label{eq:endpoint-mass}
 \int_{2\pi-\delta/2}^{2\pi}V\dd t
 \lesssim\int K_M V\dd t
 \lesssim M^{-1}+M\hat\beta/L=O(\delta).
\end{equation}
Split the positive-side interval at \(2d_*\) and \(\delta/2\). The third moment on the first part is at most \((2d_*)^3\). On the latter two parts use \eqref{eq:weighted-tail} together with \(V=O(\hat\beta)\) and \eqref{eq:endpoint-mass}, respectively, to obtain
\[
 \gamma\int_{0<u<\delta}u^3 h_L(t)\dd t
 \lesssim\frac{\gamma}{L^3}(1+\hat\beta\log L+1)
 =O(L^{-3}(\log L)^3)=o(\varepsilon/L^2).
\]
The denominator estimate \eqref{eq:reweight-norm} and the numerator estimates yield \(\EE[(Y-\vartheta)^2]\le \ell_{L,\hat\beta}(1+o(\varepsilon))\) and \(\EE Y\ge2\pi-\delta-O(L^{-1})\). Here \(Q=L^{-5/2}\), so the replication variance in \eqref{eq:geom} is also \(o(\varepsilon/L^2)\). Using \eqref{eq:weighted-gap}, expanding the effective degree \(L+2-2\hat\beta/\delta\) and the lower bound for the mean gives
\begin{equation}\label{eq:upper}
 N^2v_L^{\mathrm H}
 \le 1+\left(\frac{A}{\pi}+\frac{7}{\pi A}\right)\varepsilon
       +o(\varepsilon).
\end{equation}
Taking \(A=\sqrt7\) gives the coefficient \(2\sqrt7/\pi\).

Choose admissible densities approximating \(v_L^{\mathrm H}\) with an error \(o(\varepsilon_n/n^2)\) in the squared coefficient of variation. By \eqref{eq:upper}, we may apply \eqref{eq:subseq} to this sequence. Since \(\sqrt{N/\log N}\,\varepsilon_n\to\sqrt2\) and \(\varepsilon/\varepsilon_n\to1\), we obtain \eqref{eq:constants}. For sequences attaining this constant, Section \ref{sec:lower} shows that the parameter ratios are bounded, and every convergent subsequence must satisfy the equality condition in \eqref{eq:subseq}. This proves \eqref{eq:sharp-parameters}.

\section*{Acknowledgments and AI disclosure}
This research was conducted primarily with ChatGPT through its web interface under a Plus subscription. Codex assisted with manuscript preparation. The author has read the entire manuscript. No formal proof verification was performed.

\end{document}